\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,geometry,fancyhdr,microtype}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{RGB}{22,51,74}
\definecolor{teal}{RGB}{0,101,102}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\G}{G_{p,m}}
\newcommand{\La}{\Lambda}
\newcommand{\Div}{\operatorname{div}}

\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\length}{\operatorname{length}}

\allowdisplaybreaks
\begin{document}
\renewcommand{\textbullet}{\ensuremath{\bullet}}
\begin{center}
{\LARGE\bfseries\color{ink} Torsion-free pro-\(2\) counterexamples to Wadsley's\\[4pt] Euler characteristic conjectures}\\[9pt]
{\large Characteristic divisors and integral local systems on flat manifolds}
\end{center}
\begin{abstract}
For every \(m\ge2\) we give a torsion-free virtually abelian pro-\(2\) group of dimension \(3m\) on which every element has centralizer dimension at least \(m\). Its lattices of rank \(8m\) realize every Euler characteristic \(2^a\), with \(a\) an arbitrary integer. These lattices have canonical dimension one. The construction prescribes a characteristic divisor over any multivariable coefficient algebra, including its vertical multiplicity at \(2\). A comparison of based complexes for a product of flat manifolds removes the ambiguity left by rational averaging. The same manifolds admit unimodular integral local systems whose torsion valuations at any finite set of primes can be prescribed independently. We give a linear lower bound on the rank needed for a nontrivial value.
\end{abstract}

\section{Statements and scope}
For a compact \(p\)-adic Lie group \(G\) without \(p\)-torsion write \(\La(G)=\Z_p[[G]]\). For a nonzero finitely generated compact left module \(M\), set
\[
 d_G(M)=1+\dim G-\min\{i:\Ext^i_{\La(G)}(M,\La(G))\ne0\}.
\]
We use continuous homology. When all homology groups are finite put
\(\chi(G,M)=\prod_i |H_i(G,M)|^{(-1)^i}\).
Let \(c(G)\) be the minimum of \(\dim C_G(g)\) over \(g\in G\), and \(b(G)\) the minimum dimension of the generalized 1-eigenspace of \(\Ad(g)\).

Wadsley \cite[Introduction]{W} proposed triviality of the defined Euler characteristic under either of the bounds \(d_G(M)<c(G)\) and \(d_G(M)<b(G)\). The example in \cite{MRN} uses holonomy \(A_5\) of order prime to \(p\) and a gap of one. Here the gap tends to infinity, the holonomy is elementary abelian, and at \(2\) the group itself is pro-\(2\). At 2 this also places the examples inside the finite-by-pro-\(p\) class singled out by a necessary condition in \cite{W}. No theorem from \cite{MRN} is needed below.

\begin{thm}\label{main}
For every prime \(p\) and \(m\ge2\) there is a compact \(p\)-adic Lie group \(\G\) without \(p\)-torsion with open normal translation group \(V=\Z_p^{3m}\) and quotient \(D=(C_2)^{2m}\), such that
\[
 \dim\G=3m,\qquad c(\G)=b(\G)=m.
\]
At \(p=2\) it is torsion-free and pro-\(2\). For each \(a\in\Z\) there is a free \(\Z_p\)-lattice of rank \(8m\) satisfying
\[
 I_V^3M=0,\quad d_{\G}(M)=1,\quad
 \chi(\G,M)=p^a ,
\]
where \(I_V\) is the augmentation ideal of \(\La(V)\). Every lattice on this group with defined nontrivial Euler characteristic has rank at least \(2m+2\). No nonzero lattice killed by \(I_V^2\) has defined Euler characteristic.
\end{thm}

The word lattice refers to a finite free \(\Z_p\)-module with continuous group action. At odd primes our groups contain involutions and are not pro-\(p\). The groups are virtually abelian with no global fixed translation. For the examples every sufficiently small open subgroup has positive-rank coinvariants, since it acts trivially on a nonzero free quotient. Thus the hypothesis of Totaro's small-open theorem \cite[Theorem 0.1]{T} fails. The mod-\(p\) theorem of Ardakov and Wadsley \cite[Theorem A]{AW} has a different coefficient category.

Let \(R=\Z_p[[\Gamma]]\) for \(\Gamma=\Z_p^s\), \(s\ge0\), and let \(\mathfrak m\) be its maximal ideal. For \(M\) finite free over \(R\), with \(R\)-linear \(G\)-action and torsion \(R\)-homology, define
\[
 \mathcal D_G(M)=
 \sum_{\operatorname{ht}\mathfrak q=1}
 \left(\sum_i(-1)^i\length_{R_{\mathfrak q}} H_i(G,M)_{\mathfrak q}\right)[\mathfrak q].
\]
For \(s=1\) this is the divisor of the alternating characteristic product, or Akashi series, with normal subgroup \(G\) of \(G\times\Gamma\).

\begin{thm}\label{family}
Fix \(p,m\) as above. For any \(r\ge1\), any \(Z\in M_r(\mathfrak m)\) and any \(k\in\{m-1,\ldots,2m-1\}\), there is an \(R\)-free module \(M\) of rank \(8mr\) for \(\G\times\Gamma\) with \(I_V^3M=0\) and canonical dimension \(s+1\). Over \(R[1/p]\) the complex computing \(\G\)-homology is homotopy equivalent to
\[
 (R[1/p]^r)_{k+1}\xrightarrow{Z}(R[1/p]^r)_k.
\]
If \(\det Z\ne0\), the integral homology is \(R\)-torsion and
\[
 \mathcal D_{\G}(M)=(-1)^k\Div_R(\det Z).
\]
The identity includes the prime \((p)\). The construction commutes with continuous local substitutions into another such coefficient ring, with the determinant condition imposed anew.
\end{thm}

In particular every divisor of \(R\) is attained in rank at most \(16m\) over \(R\), by using the positive and negative parts and unique factorization. The zero divisor is treated below. For \(G=\G\) the two minimum dimensions for \(G\times\Gamma\) are \(m+s\). The gap remains \(m-1\). The assertion over \(R[1/p]\) does not assert integral concentration in one degree.

\section{The group and a finite free resolution}
Use affine coordinates \((w,\delta)\) for \(x\mapsto w+\delta x\). Let \(H\) be generated by \(\Z^3\) acting by translations and
\[
 A=((1/2,1/2,0),\operatorname{diag}(1,-1,-1)),\qquad
 B=((0,1/2,1/2),\operatorname{diag}(-1,1,-1)).
\]
Its four translation cosets have representatives \(1,A,B,AB\), as is seen by multiplying modulo integral translations. The nonidentity linear parts each fix one coordinate, and the corresponding translation component on that coordinate is a half-integer of odd numerator. Thus the action is free, discrete and cocompact. This is the three-dimensional Hantzsche--Wendt group. Put \(H_p=\overline H\) in the \(p\)-adic affine group and \(\G=H_p^m\). The description by four cosets remains valid over \(\Z_p\). At 2 the fixed-coordinate argument still applies and every nontranslation has square a nonzero translation. At odd primes the group is \(\Z_p^3\rtimes (C_2)^2\) in each factor. There is no \(p\)-torsion in either case. The centralizer meets \(V\) in \(V^\delta\), open in the centralizer. The linear parts act semisimply on the Lie algebra, proving the dimension assertions.

The cellular chains of the tiling by cubes of side \(1/2\) give a finite free resolution of the trivial right \(\Z[H]\)-module, using inverse deck transformations for the right action. Cells have trivial stabilizers, since an affine isometry preserving a cube fixes its center. Choose oriented representatives. After extension to \(\La(H_p)\) the complex \(P\) still resolves \(\Z_p\). Indeed restriction to translations gives precisely the discrete restricted complex extended from \(\Z[\Z^3]\) to \(\Z_p[[\Z_p^3]]\), by the same four coset representatives. Before extension this is homotopy equivalent to the Koszul resolution on three generator differences. After extension those differences are a regular sequence of power series variables. This argument uses no flatness of the entire ring map. The product tiling gives the corresponding resolution \(P^{(m)}\) for \(\G\). Each factor has alternating sum of free ranks zero, by the restricted resolution or the cellular ranks \(2,6,6,2\).

\section{Comparison without an undetermined power of two}
We include the normalization argument since the coinvariant functor for \(D\) is not exact over \(\Z_2\). Write \(F=\operatorname{Frac} R\). If \(I_V^hM=0\), the logarithms of the translation generators give commuting nilpotent operators \(N_i\) on \(M_F\), with all products of length \(h\) zero. For an affine lift \(g=(w,\delta)\), the operator
\(\exp(-\sum_i w_iN_i)g\) depends only on \(\delta\) and gives a \(D\)-action. Indeed conjugation carries the translation logarithms by the indicated signs, and the translation components satisfy the affine product law. Write \(W=F^{3m}\) with the linear sign action, and let \(e_i\) be its ordered coordinate basis. Consider
\[
 K_i(M_F)=(M_F\otimes_F\textstyle\bigwedge^i W)^D,\qquad
 \partial=\sum_j N_j\otimes\iota_{e_j^*}.
 \tag{1}
\]
Use a basis in each sign space of \(M_F\) and the increasing wedge basis, retaining just invariant pairs.

For a based acyclic complex over a field with discrete valuation \(v\), denote its additive torsion by \(\tau_v\). In degree \(i\) take the valuation of the determinant of a boundary basis followed by lifts of the preceding boundary basis, relative to the given basis, and sum with signs \((-1)^i\). Thus an invertible differential \(L\) from degree \(k+1\) to \(k\) contributes \((-1)^k v(\det L)\). Changing the boundary bases cancels between adjacent degrees. For a complex over a DVR with free bases and torsion homology this equals the alternating length of homology, by diagonalizing the inclusions of boundaries in cycles. It adds in exact sequences of acyclic complexes with compatible bases, by lifting boundary bases and using block triangular determinants.

\begin{lem}\label{compare}
For \(m\ge2\) and \(M\) finite free over \(R\) killed by some \(I_V^h\), there is a homotopy equivalence over \(F\) from the cellular complex with coefficients in \(M_F\) to (1). It exists also over \(R[1/p]\) with the corresponding invariant terms. When (1) is acyclic, its \(\tau_{v_{\mathfrak q}}\) equals the multiplicity of \(\mathcal D_{\G}(M)\) at every height-one prime \(\mathfrak q\).
\end{lem}

\begin{proof}
For one factor put \(S=\Q_p[[X_1,X_2,X_3]]\), and let \(B_0=S\rtimes D_0\) for the corresponding sign group \(D_0\). Map the completed group ring to this ring by
\[
 (w,\delta)\longmapsto\exp(w\cdot X)\delta .
\]
On translations this substitutes \(\exp(X_i)-1\) for the generator differences, and the four cosets extend the map. The earlier restriction argument proves that \(P\otimes B_0\) resolves the trivial right module, since \(\exp(X_i)-1\) is \(X_i\) times a unit. The ordinary Koszul resolution on \(X\) with right equivariance is another projective resolution. Explicitly its terms are
\(\bigwedge^i\Q_p^3\otimes_{\Q_p[D_0]} B_0\)
using the right sign action. The differential removes a wedge letter and multiplies the coefficient on the left by the corresponding variable. Projectivity follows by averaging in characteristic zero. After tensoring with a left module the resulting coinvariants identify with invariants by averaging. On matching sign pairs this sends the class of the pair to itself.

Choose comparison maps and homotopies in each factor. Extend them to the many-variable ring and take their external product. The product source and target are the cellular and Koszul resolutions over the formal skew group ring. This follows directly from their product bases and differentials. Evaluating on \(M[1/p]\) is legitimate because power series are truncated by nilpotence and the group action is the normalized action above. Both group-ring actions agree on all elements by expanding in the translation variables and the finitely many cosets. This proves the homotopy assertion.

For the normalization use the based mapping cone of this comparison over \(F\). A change of basis in \(M_F\) on the cellular side has total exponent zero since the alternating free rank is zero. On the Koszul side the multiplicity polynomial for one specified sign character in one block is
\[
 1+u^3\ \text{ for the trivial character},\qquad
 u+u^2\ \text{ for each nontrivial character}.
 \tag{2}
\]
For several blocks take products. All vanish at \(u=-1\), so the same independence holds for a change within each sign space. Filter by powers of the logarithm ideal and refine each quotient into one-dimensional characters. In bases adapted to this flag, the cones form exact sequences of based acyclic complexes. It suffices to prove zero torsion for each character.

On a character the comparison is the tensor product of the individual comparisons, with tensor bases up to permutation. Replace the factors in turn. The cone for each replacement is, up to signs, the tensor product of an acyclic cone and the other complexes. Its torsion is zero. Indeed filtering by the other complex gives a sum of shifts of the first cone with total multiplicity the other complex's Euler rank, zero since \(m\ge2\). For clarity, the torsion of the cone of a quasi-isomorphism equals the target torsion minus the source torsion when homology bases are included between boundaries and lifts, and chosen compatibly across the map. To see this, split the complexes in these bases into boundary pairs and homology, then remove the off-diagonal null-homotopic components by triangular changes of basis in the cone. What remains has unit differentials. This also proves additivity under composition. Hence the full cone has zero torsion. In the acyclic case this proves the claimed equality using the cellular \(R\)-basis at each localization.
\end{proof}

\section{The cycle of sign characters}
Label the three nontrivial characters in each block by \(1,2,3\), in the order of the coordinate axes, so \(1+2=3\) in the character group. Use \(0\) for its identity. In \(\{1,2\}^m\), start with all ones and flip coordinates \(1,\ldots,m,1,\ldots,m\) in that order. This gives a cycle of \(l=2m\) distinct vertices \(c_i\) with edges from \(c_i\) to \(c_{i+1}\) (indices modulo \(l\), starting at 0). Indeed a proper nonempty interval shorter than a full turn flips some coordinate an odd number of times. Write \(j(i)=1+(i\bmod m)\). On edge \(i\) change just this coordinate to \(0\) or \(3\), giving two intermediate characters \(U_i,L_i\).

Take three stages, each character slot carrying \(R^r\). The stages are
\[
 M_0=\bigoplus_i c_i,\qquad
 M_1=\bigoplus_i(U_i\oplus L_i),\qquad
 M_2=\bigoplus_i c_i .
\]
Here the notation denotes the corresponding copies with their sign action. First work over \(R[1/p]\). Use commuting invertible \(r\)-by-\(r\) matrices \(P_i,R_i,Q_i\), all in one commutative subalgebra. On an edge with tail \(a\) and head \(b\), prescribe the following arrows.
\[
\begin{array}{c|cc|cc}
 &M_0(a)\to *& M_0(b)\to * & *\to M_2(a)& *\to M_2(b)\\
 \midrule
 *=U_i & P_i & I & Q_i & I\\
 *=L_i & R_i & I & Q_i & P_i R_i^{-1}
\end{array} \tag{3}
\]
Each arrow belongs to the operator indexed by its character difference, a single coordinate axis in block \(j(i)\). Within that block the arrows incident to the endpoint carrying label \(a_j\) use axis \(a_j\) at \(U_i\) and axis \(3-a_j\) at \(L_i\). All unlisted entries vanish.

These operators commute. A path of length two must stay on one edge. A return to the original endpoint uses the same axis twice. Between different endpoints the two orders give respectively \(P_i=P_iR_i^{-1}R_i\) in one direction and \(Q_i=Q_i\) in the other. All products of length three vanish. The indexing by character difference gives sign equivariance.

Multiply all operators by a common nonzero scalar \(s_0\), obtaining logarithms \(N_j\). For the choices below \(s_0=4p^2\) suffices. Define the action by
\[
 (w,\delta)\longmapsto
 \left(I+N(w)+\tfrac12N(w)^2\right)\rho_D(\delta),
 \qquad N(w)=\sum_j w_jN_j . \tag{4}
\]
The truncated exponential, commutativity and equivariance prove the group law. In our choices each entry before scaling lies in \(p^{-1}R\) and \(w_j\in\tfrac12\Z_p\). Consequently \(N(w)\) has entries in \(2pR\). Both (4) and its inverse are integral and continuous, including at 2.

\subsection*{Two differentials for each choice of exterior degrees}
For \(\beta\in\{0,1\}^m\) let \(d_\beta=m+|\beta|\). At an endpoint with coordinate \(a\in\{1,2\}\) take the singleton \(\{a\}\) for bit 0 and the complementary pair \(\{3-a,3\}\) for bit 1. These wedges exhaust the endpoint basis in (1). Along an edge, keep the other blocks unchanged. The following table records the intermediate wedges. Entries in the first column of wedges receive the differential from \(M_0\). Those in the second supply the differential into \(M_2\).
\[
\begin{array}{c|cc}
 \beta_{j(i)} &\text{receives from }M_0&\text{maps to }M_2\\
 \midrule
 0& U_i:\varnothing & L_i:\{1,2\}\\
 1& L_i:\{3\} & U_i:\{1,2,3\}
\end{array}
\]
Each receiving wedge is killed by all outgoing arrows. Thus these are disjoint two-term complexes \(A_\beta\) in degrees \(d_\beta,d_\beta-1\) and \(B_\beta\) in degrees \(d_\beta+1,d_\beta\), all of size \(lr\). Up to signs, their determinants are
\[
\begin{split}
 \det A_\beta&=\pm s_0^{lr}\det\left(
 \prod_{\beta_{j(i)}=0}P_i\prod_{\beta_{j(i)}=1}R_i-I\right),\\
 \det B_\beta&=\pm s_0^{lr}\det\left(
 \prod_iQ_i-\prod_{\beta_{j(i)}=0}P_i R_i^{-1}\right).
\end{split}\tag{5}
\]
Indeed prefix signs from earlier blocks are constant on each edge. In the receiving column the removed letter is always the first local letter. In the outgoing column the signs for the two endpoints are opposite. The latter gives \(l\) sign changes around the cycle, an even number. After extracting those signs the two block entries per edge yield (5) by elimination along the cycle. For instance, for \(A_\beta\) one can solve successively for the head variables using identity blocks and the final equation is the product minus the identity up to sign. For \(B_\beta\) the same elimination applies over \(R[1/p]\) after factoring the invertible head blocks. This describes the equivalences of two-term complexes as well as their determinants.

\section{Choosing the divisor}
\begin{proof}[Proof of Theorem \ref{family}]
Choose \(\eta\) with \(m+|\eta|-1=k\). Put \(Q_i=p^2 I\) and
\(E_0=I+Z\), \(E_i=I\) for \(i\ne0\). Use
\[
 (P_i,R_i)=
 \begin{cases}
 (E_i,pI)&\eta_{j(i)}=0,\\
 (pI,E_i)&\eta_{j(i)}=1.
 \end{cases} \tag{6}
\]
For \(A_\eta\) the matrix inside the determinant in (5) is \(Z\). For any other bit string the product has a factor \(p\), so the difference from \(I\) is invertible over \(R\). In the second line of (5) the second product equals \(p^{u_\beta}U_\beta\) with \(U_\beta\in\mathrm{GL}_r(R)\) and
\[
 u_\beta=2\sum_{j=1}^m(1-\beta_j)(2\eta_j-1),\qquad
 -2m\le u_\beta\le 2m .
\]
The first product there is \(p^{4m}I\). The difference thus has determinant \(p^{r u_\beta}\) times an \(R\)-unit. This proves the asserted equivalence after inverting \(p\), including for singular \(Z\).

For nonsingular \(Z\), Lemma \ref{compare} computes the divisor using (5). The scalar \(s_0^{lr}\) cancels between \(A_\beta\) and \(B_\beta\). The sum \(\sum_\beta(-1)^{|\beta|}u_\beta\) vanishes because \(m\ge2\) and each summand in the defining expression for \(u_\beta\) misses another bit. The remaining contribution is precisely \((-1)^k\Div_R(\det Z)\). This cancellation is needed even at \(p=2\).

For the dimension, restriction to the open group \(V\times\Gamma\) preserves grade. Indeed projection of the large group algebra to the identity coset identifies the large algebra with its relative dual by \((x,y)\mapsto\operatorname{pr}(xy)\), as is seen on inverse coset bases. Restricting a free resolution and applying adjunction gives the Ext identification. Over \(\La(V\times\Gamma)\) the three successive quotients are finite free over \(R\) with trivial \(V\)-action. Their Ext is nonzero exactly in degree \(3m\) by the regular sequence of translation variables, and the same holds for \(M\) by the long exact sequences. Hence the canonical dimension is \(s+1\). All formulas in (6) are preserved by the indicated local substitutions, including inversion of \(I+Z\).
\end{proof}

Taking \(s=0,r=1,Z=p^{|a|}\) and choosing the parity of \(k\) proves the realization for \(a\ne0\). For zero take \(P_i=R_i=p\), \(Q_i=p^2\) on every edge. Both differences in (5) are then units and the scale cancels. This gives \(\chi=1\) in the same rank.

\section{The rank obstruction}
We prove the last assertions of Theorem \ref{main}. First separate the simultaneous generalized eigenvalue \(1\) for all translations on \(M_{\Q_p}\) from the remaining weights. This decomposition is \(G\)-stable since the set consisting of the trivial weight is stable under conjugation. It may be formed after a finite splitting extension. Valuations in this extension are normalized by \(v(p)=1\). An arbitrary change of the coefficient basis has zero total exponent in the based cellular complex.

\begin{lem}
The complementary translation weights have acyclic rational cellular complex and contribute zero valuation.
\end{lem}
\begin{proof}
Take a composition series over an algebraic closure, defined over some finite extension. Each simple constituent is a tensor product of simple representations of the factors. Indeed the image algebras of the factors commute. The sum of the translates of a simple submodule for the first algebra under all other factors is the entire simple module, hence is isotypic and semisimple for the first algebra. Evaluation identifies it with that simple submodule tensored with its multiplicity space, and one continues on the latter. This argument only involves finite-dimensional image algebras. The simple factors can be taken continuous, as seen from the restricted actions and multiplicity spaces.

At least one factor has no trivial generalized translation weight. Its translation Koszul complex is acyclic since on each joint weight space some generator difference is invertible. Passage to the finite quotient in characteristic zero preserves this vanishing by Hochschild--Serre. Hence the corresponding factor cellular complex is acyclic. Its tensor product with the others has zero torsion valuation by the same filtration argument as in Lemma \ref{compare}. Every other cellular factor has Euler rank zero. Passing up the composition series proves the claim. No integral splitting of the weight spaces is required.
\end{proof}

The trivial generalized weight part has nilpotent logarithm ideal and admits the calculation of Lemma \ref{compare} over the field. Suppose first that all products of two logarithms vanish. Split off the subspace of images, using a sign-equivariant complement. Write \(A\) for the complement and \(B\) for the image subspace. Then (1) has only maps from \(A\) to \(B\). If it is acyclic, the corresponding exterior multiplicity polynomials satisfy \(P_A(u)=uP_B(u)\). Each is palindromic in degree \(3m\) by (2). Taking reciprocals yields \(P_A(u)=u^{-1}P_B(u)\), forcing both to vanish. Every character occurs by (2), so the module is zero. In particular this applies to \(I_V^2M=0\).

For a general unipotent part draw a graph on its distinct sign characters, joining two if some logarithm has a nonzero block between them. The complex splits by connected components. Take a component of nonzero torsion valuation. Call an axis active on the component if its logarithm is nonzero there.

\begin{lem}
Each block in such a component contains at least two active axes.
\end{lem}
\begin{proof}
Suppose all actions in a block except possibly that of axis \(x\) vanish. Denote the other two axes by \(y,z\). Their four exterior choices have the four distinct sign weights of this block. Keep their wedges fixed and group the empty and double wedges together, and the two singleton wedges together. For each pair the two required characters differ by \(\chi_x\), the sign of \(x\). Equivalently, on the complex with \(y,z\) removed take invariants for \(\ker\chi_x\) in \(D\), or its \(\chi_y\)-isotypic part. These two descriptions match on the sign bases by permutation. In the first pair the shifts are 0 and 2, both even. In the second pair both shifts are 1. Removing the inactive wedges therefore preserves acyclicity and preserves torsion valuation up to the common parity sign in each pair. More explicitly the differential on the remaining complex commutes with \(D\), so the two summands can be shifted back separately without mixing them.

On \(\ker\chi_x\) the \(x\)-axis is trivial. Each resulting complex is the cone of \(N_x\) on the corresponding complex with all three axes of this block omitted. Acyclicity forces this nilpotent map to induce an isomorphism on homology. The smaller complex must itself be acyclic, so its cone has zero torsion by cancellation of the two shifts. This contradicts the choice of component.
\end{proof}

The active labels therefore span the \(2m\)-dimensional character space over \(\F_2\). They are differences of vertices, so at least \(2m+1\) distinct characters occur. If the component has dimension exactly \(2m+1\), its weights are affinely independent and all multiplicities one. Each nonzero difference occurs for a unique unordered pair. Each logarithm can use at most that pair, in just one direction by nilpotence. Its square is zero. A nonzero composition for different axes would, by commutativity, require two paths with the axes interchanged, giving the same difference on distinct pairs. This is impossible. All products of two logarithms vanish, which was already excluded. This proves the stated lower bound.

\section{An integral consequence on a fixed flat manifold}
Let \(Y_m=(H\backslash\mathbf R^3)^m\), a closed oriented flat manifold.
\begin{cor}\label{flat}
Let \(m\ge2\). For any finite set \(S\) of primes and integers \(a_p\) for \(p\in S\) there is a rank-\(8m\) integral local system \(\mathcal L\) of determinant one on \(Y_m\) with finite homology and
\[
 \sum_i(-1)^i v_p\bigl(|H_i(Y_m,\mathcal L)|\bigr)=a_p
 \qquad(p\in S).
\]
\end{cor}
\begin{proof}
Use the scalar arrays (3). At each prime choose the rational parameters of the example with the prescribed exponent, including the separate zero case. The unscaled determinant differences in (5) are nonzero and have locally constant valuations near these parameters. Simultaneously approximate the finitely many arrays by rational numbers, using weak approximation, keeping the factors and differences nonzero. For empty \(S\) one may first include a prime with exponent zero. Choose a single positive integer scale divisible by four times all denominators of the arrows. Then (4) and its inverse are integral for \(H^m\). Its determinant is one since the two endpoint stages repeat, and each block contributes the character \(3\) twice from the two intermediate pairs on its two edges. The scale has no effect on the torsion by (5). The action extends to each \(\G\) at the specified primes by (4), or by continuity and density. The cellular complex over \(\Z_p\) is the scalar extension of the integral cellular complex. It is rationally acyclic and has the required valuation at each specified prime by Lemma \ref{compare}. This proves the corollary. Other prime divisors are unrestricted.
\end{proof}

\section*{Checks and limitations}
An exact exterior-algebra calculation for \(m=2,3,4,5\) checked 4,832 signed determinants in 176 parameter sets. A separate computation used actual cubical faces in dimension six. With \(Z=p^n\), scale \(4p^2(1+p^n)\) and the bits shown, rational elimination on cellular chains of total dimension 4,096 gave
\[
\begin{array}{c|rrrrr}
(p,n,\eta)&(2,1,00)&(2,4,10)&(2,5,01)&(3,2,11)&(5,3,10)\\
\midrule
v_p(\chi)&-1&4&5&-2&3
\end{array}
\]
The extra unit clears ordinary integer denominators for these tests. Neither calculation is needed for the proofs. The construction does not identify the lattices with class groups or Selmer modules, and leaves the odd pro-\(p\) case and the optimal rank open. The comparison concerns the two dimension conditions in Wadsley's introduction. It does not assert priority for the earlier counterexamples for general virtually abelian groups. The accompanying independent script verifies 30 invariant-complex examples over exact rationals at the primes 2, 3 and 5. These finite checks supplement rather than replace the proof.

\noindent AI tools used: ChatGPT
\end{document}